%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\input{publication-style.tex}
\renewcommand{\F}{\mathbb F_5}
\newcommand{\AGL}{\operatorname{AGL}(1,5)}
\input{metadata.tex}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfsubject={Version \ReleaseVersion},pdfkeywords={\PaperKeywords},pdflang={en}}
\title[\ShortPaperTitle]{\PaperTitle}
\author{\PaperAuthor}
\thanks{\PaperAuthorNote}
\date{\PaperDate}
\begin{document}
\begin{abstract}
Among fifth-root Hadamard matrices of order 25, exactly 562,546 monomial equivalence classes admit a nonzero translation of the row or column exponents modulo constant vectors. We allow independent row and column permutations and rephasings. Transposes and Galois conjugates count separately unless already equivalent. A finite calculation with ten profile orbits gives 284,041 classes on each side and 5,536 on both. Adjoining transposition leaves 281,683 classes. Each of the 820 transpose-stable classes in this family has a symmetric representative.

A common Fourier change of coordinates expresses the full rational dimension as the dimension of an intersection of four fixed spaces. In this family the sharp gap between the real and rational dimensions of the first-order phase deformation space is 80. With \(\zeta=\exp(2\pi i/5)\), six classes have the same angular Berezin characteristic polynomial as the Fourier matrix of \(\mathbb F_5^2\), and four of them attain 80. Outside these six classes the sharp gap is 48, attained by 26 classes. One such maximizer and another matrix have identical characteristic polynomials at all four Galois embeddings, yet their dephased rational defects are 16 and 40.
\end{abstract}
\maketitle

\section{Projective translations}

Write \(F=\F\) and \(\zeta=\exp(2\pi i/5)\). A fifth-root Hadamard matrix \(H\in BH(25,5)\) has entries \(H_{xy}=\zeta^{e(x,y)}\) with \(e(x,y)\in F\) and satisfies \(HH^*=25I\). By \emph{ordinary equivalence} we mean independent permutations and rephasings of the rows and columns. Transposition and Galois conjugacy are separate operations. Arbitrary unit rephasings give no more identifications than fifth-root rephasings. Indeed, every product of a row and a column multiplier must be a fifth root. Moving a common scalar between the multipliers sets one column multiplier to 1, after which all multipliers are fifth roots.

A nonzero projective translation of the row exponents forces a five-by-five block structure. We use this structure twice. It reduces the count of equivalence classes to ten profile orbits, and it lets us compare real and rational deformations even when the Berezin eigenvalues agree with multiplicity.

Let \(\mathbf 1\) be the all-ones vector. The projective rows are the exponent rows modulo constant vectors. They are distinct by orthogonality. Define their set and its translation kernel by
\[
 \mathcal{R}=\{[e(x,\cdot)]:x=1,\ldots,25\}\subset F^{25}/F\mathbf{1},
 \qquad K_R=\{v\in F^{25}/F\mathbf 1:\mathcal{R}+v=\mathcal{R}\}.
\]
The column kernel \(K_C\) is the row kernel of \(H^{\mathsf T}\). Rephasings and permutations translate or permute the projective words or their coordinates, preserving both kernel orders. The generalized Hadamard code consists of all exponent rows and their translates by constant vectors. Its usual code kernel modulo constants is \(K_R\) \cite{drv}. These kernels describe translations, whereas the complex matrix \(H\) is invertible.

Over the prime field \(F\), invariance under translation by one word gives invariance under all its scalar multiples, as required in the code definition \cite[Section~I,~before~Lemma~1.1]{drv}. Dougherty, Rifà and Villanueva bound the code rank in terms of kernel dimension and give the distribution for order 16 over \(\mathbb F_4\) \cite[Proposition~4.12~and~Example~4.13]{drv}. For our count, different translations and choices of orbit representatives can describe equivalent matrices. We must determine all such identifications. We count transpose-stable classes only within the union of the row and column families.

\begin{theorem}[Classes with a row or column translation]\label{th:census}
There are 284,041 ordinary classes with \(K_R\ne0\), the same number with \(K_C\ne0\), and 5,536 with both nonzero. The union has 562,546 ordinary classes. After adjoining transpose the union has 281,683 classes and the intersection has 3,178. Exactly 820 ordinary classes are fixed by transposition, all in the intersection. Each contains a symmetric matrix.
\end{theorem}

We first recover a block construction from the translation. Section~2 determines which choices in that construction give the same class and completes the proof of Theorem~\ref{th:census}.

\begin{lemma}[Normal form in \(BH(25,5)\)]\label{lem:normal}
A matrix admits a nonzero row translation if and only if it is ordinarily equivalent to a matrix with exponent table
\begin{equation}\label{eq:normal-form}
 e((s,a),(k,t))=ak+\pi_k(s)t+D(s,k),\qquad s,a,k,t\in F,\quad \pi_k\in S_5.
\end{equation}
Here \(S_5\) permutes \(F\), and \(D:F^2\to F\) is an arbitrary phase table. Nonzero translations exist on both sides exactly when the table can be chosen with all \(\pi_k=\mathrm{id}\).
\end{lemma}
\begin{proof}
Order the rows of~\eqref{eq:normal-form} by \((a,s)\). Its \((a,k)\) block is \(\zeta^{ak}B_k\), with \(B_k(s,t)=\zeta^{\pi_k(s)t+D(s,k)}\). This is Di\c{t}\u{a}'s construction \cite[equation~(14)~and~Proposition~2]{dita} with outer Fourier matrix and both factors divided by \(\sqrt5\) in the unitary convention. Transposing the exponent table gives the Kronecker sum of \cite[Section~II,~Table~I]{drv}, with the inner block now depending on the block row. We show why every nonzero row translation leads to~\eqref{eq:normal-form}.

A nonzero translation has order five and moves every projective word. Choose a representative \(f\) of the translation word. On each of the five cycles choose the initial exponent row \(E\) and use \(E+af\) for its five successive rows, \(a\in F\). This requires only row rephasings, since the prescribed and original representatives differ by constants. The cycle closes because \(5f=0\). Orthogonality of a row and its translate gives \(\sum_y\zeta^{f(y)}=0\). As the minimal polynomial is \(1+X+\cdots+X^4\), each value of \(f\) occurs five times. Label the row cycles by \(s\), positions in them by \(a\), and the columns by fibre \(k=f(y)\) and position \(t\); then \(e=ak+E_k(s,t)\). Fix distinct row cycles \(s,r\) and write \(C_k\) for the inner product in fibre \(k\) at \(a=b=0\). The inner products at all differences \(u=a-b\) give
\[
 C_k=\sum_t\zeta^{E_k(s,t)-E_k(r,t)},\qquad
 \sum_k\zeta^{uk} C_k=0\quad(u\in F).
\]
These are all five Fourier coefficients of \((C_k)_k\). Inversion gives \(C_k=0\) for every \(k\), so each block belongs to \(BH(5,5)\).

The order-five Fourier classification \cite[Theorem~1.1,~\(p=5\)]{hkm} has a short direct check here. Dephase the block and arrange the first nonzero exponent row as \(t\). Each remaining row is a permutation \(p\) fixing zero for which \(p(t)-t\) is also a permutation. Of the 24 permutations fixing zero, only \(2t,3t,4t\) pass this test. Thus for each \(k\) a column permutation and column phases write its rows as \(\pi_k(s)t+D(s,k)\) without independently relabelling \(s\) in the original matrix. Conversely, different \(s\) give zero inner product in each \(t\)-sum, and for equal \(s\) and different \(a\) the \(k\)-sum vanishes. Translation in \(a\) adds the nonconstant word \(k\).

Suppose now there are row and column translations \(U,V\). Row phases and column phases independently absorb the constants in their defining equations, so we can write their increments as \(f(y)\), \(g(x)\). The same mixed difference calculated two ways gives
\[
 f(Vy)-f(y)=g(Ux)-g(x)=c
\]
with \(c\) independent of \(x,y\). If \(c=0\), \(V\) preserves every fibre of \(f\) and \(U\) every fibre of \(g\). Each fibre has five elements and is therefore a single orbit. Starting the two cyclic coordinates at one representative in each fibre gives \(ak+st+D(s,k)\). If \(c\ne0\), label the \(U\)-orbits by \(s\) and the \(V\)-orbits by \(k\). Take their unique starting points \(x_s,y_k\) with \(g(x_s)=f(y_k)=0\). Now \(f(V^t y_k)=ct\), so \(e(U^a x_s,V^t y_k)=cat+D(s,k)\) with \(D(s,k)=e(x_s,y_k)\). This gives a tensor product whose second factor, by orthogonality, belongs to \(BH(5,5)\). Both factors are Fourier. After reducing \(D(s,k)\) to \(sk\), take \((ct,k)\) as the new column coordinates. This gives~\eqref{eq:normal-form} with all \(\pi_k=\mathrm{id}\). Conversely, in that form translation in \(a\) adds the word \(k\), and translation in \(t\) adds the word \(s\).
\end{proof}

\section{Counting once, and counting with transpose}
A translation subgroup acts freely on the 25 projective rows. If it has order 25, those rows form a coset of a two-dimensional vector space over \(F\). Translate one row to zero and choose representatives vanishing in one coordinate. The columns are now the distinct linear functionals on this space (repetition contradicts column orthogonality). This gives the character table \(F_5\otimes F_5\), where \(F_5=(\zeta^{st})_{s,t\in F}\). Every other matrix with \(K_R\ne0\) has row kernel of order five. Thus the row cycles in~\eqref{eq:normal-form} are intrinsic except in the Fourier case. Even there, choosing a generator leaves the count unchanged. An invertible linear change on the row plane and its dual change on the columns preserve the character table and can send any nonzero translation to any other.

\begin{lemma}\label{lem:equiv}
The ordinary classes with \(K_R\ne0\) are parametrized as follows. First choose the \emph{profile} of~\eqref{eq:normal-form}, the five labels \(\AGL\pi_k\) modulo common permutation of the inputs \(s\) and affine relabelling of the fibres \(k\). Here \(\AGL\) is the group of maps \(z\mapsto uz+v\) with \(u\in F^\times\), \(v\in F\). For a representative \(\pi\), take orbits of the profile stabilizer acting by permutation of the coordinates \((s,k)\) on phase tables modulo
\begin{equation}\label{eq:phase-gauge}
 \mathcal{L}_\pi=\{f(s)+g(k)+k j(s)+\pi_k(s)h(k): f,g,j,h:F\to F\}.
\end{equation}
\end{lemma}
\begin{proof}
Align generators in the Fourier case as above. An equivalence now carries row cycles to row cycles and translation fibres to fibres. Conjugation takes a chosen translation to a single power of the target translation, so all cycles have the same nonzero step. Comparing its word on two fibres shows that the changes have the form \(k\mapsto rk+b\) and \(a\mapsto a/r+j(s)\) for \(r\ne0\). The row cycles undergo a permutation \(\sigma\). Within a fixed fibre, the alternating sum of the four exponents in~\eqref{eq:normal-form} at two \(s\)'s and two \(t\)'s is \((\pi_k(s)-\pi_k(s'))(t-t')\). Since \(\pi_k\) is a permutation, preserving these differences forces the inner column permutation to be \(t\mapsto t/u_k+h(k)\) and
\(\pi'_{rk+b}\circ\sigma=u_k\pi_k+v_k\). On substitution in~\eqref{eq:normal-form}, the shift \(b\) adds \(ba/r+bj(s)\), depending only on the row. The slope offset \(v_k\) adds \(v_kt/u_k+v_kh(k)\), depending only on the column. Rephasing absorbs both terms. For the residual change to depend only on \(s,k\), the remaining row phase must be independent of \(a\) and the remaining column phase independent of \(t\). The other changes are \(rk j(s)\) and \(u_k\pi_k(s)h(k)\). Since \(r\) and every \(u_k\) are nonzero, the choices of origins give exactly the last two summands of~\eqref{eq:phase-gauge}, while rephasing gives the first two. Conversely, the indicated permutations, shifts and rephasings realize every such change. The stabilizer preserves \(\mathcal L_\pi\), since affine substitution in \(k\) or in the output of \(\pi_k\) adds only terms of the displayed form.
\end{proof}

Normalize each output-affine coset by imposing \(\pi(0)=0,\pi(1)=1\). The six representatives have final triples \(234,243,324,342,423,432\), in order. Label them \(0,\ldots,5\) and enumerate the \(6^5\) profiles under \(S_5\times\AGL\). Thus label 1 denotes \((3\,4)\).

For a profile stabilizer element with coordinate permutation \(P\), the fixed space in the phase quotient is the kernel of the induced map \(P-I\). Kernel and cokernel have the same dimension, so the fixed dimension is
\[
 b(P)=25-\dim_F\bigl(\mathcal L_\pi+\operatorname{im}(P-I)\bigr).
\]
On each cycle of \(P\), the image of \(P-I\) consists of the vectors of sum zero. Successive partial sums give a preimage even if five divides the cycle length. Thus one can also compute \(b(P)\) by subtracting the rank of the cycle sums of the generators of~\eqref{eq:phase-gauge} from the number of cycles. Burnside's lemma gives \(\sum_P5^{b(P)}/|\operatorname{Stab}\pi|\) ordinary classes for this profile. Section~\ref{sec:spectral} justifies the last column of Table~\ref{tab:profiles}.
\begin{table}[tbp]\centering\HouseTableSize
\begin{tabular}{@{}lrrrr@{}}\toprule
Profile&Profile orbit&Phase dimension&Ordinary classes&Max.\ real defect\\\midrule
00000&6&9&5,536&96\\
00001&150&8&25,850&64\\
00011&300&7&12,250&40\\
00012&1,200&7&39,375&36\\
00112&1,200&7&39,375&32\\
00121&600&7&20,375&32\\
00123&1,200&7&39,375&32\\
00124&2,400&7&78,125&28\\
01234&600&7&19,700&32\\
01254&120&7&4,080&32\\\bottomrule
\end{tabular}
\caption{The ten profile orbits with \(K_R\ne0\). Phase dimensions are over \(F\), and the real defects are dephased.}\label{tab:profiles}
\end{table}
The profile orbit sizes sum to \(6^5\); the ordinary classes sum to 284,041. Lemma~\ref{lem:normal} identifies the first row of Table~\ref{tab:profiles} as the intersection. Thus inclusion--exclusion gives \(2(284041)-5536=562546\), without identifying a matrix and its transpose.

We now count the classes in this union that are fixed by transposition.

For the intersection, let \(W\) be the space of functions \(F\to F\) modulo affine functions. The phase quotient~\eqref{eq:phase-gauge} is \(W\otimes W\), with basis \(s^ik^j\), \(2\le i,j\le4\). The residual group is \(G=\AGL\times\AGL\), of order 400, acting by independent affine substitutions. Indeed the common row permutation in a constant profile must be affine. On this space transpose is the tensor flip \(S\). Only classes in the intersection can be transpose-stable. That the two larger one-sided families really differ is visible in~\eqref{eq:normal-form}: take \(D=0\), set \(\pi_0=(0\,1)\) and all other \(\pi_k=\mathrm{id}\). This is a nonconstant profile, so its kernel orders are \((5,1)\); transposition gives \((1,5)\).

Up to equivalence, the transpose of this example occurs in the proof of \cite[Theorem~3.6, \(q>\nobreak3\), \(h=\nobreak2\)]{drv}. At \(q=5\), an affine change of variable takes the swap in their Lemma~3.3 to \((0\,1)\).

For a \(G\)-orbit stable under \(S\), the number of incidences \((g,D)\) on that orbit with \(gSD=D\) is 400, by the orbit--stabilizer formula. Every \((A\otimes B)S\) is conjugate within \(G\) to \((I\otimes BA)S\); there are twenty pairs with a given product. For the twenty affine substitutions \(C\), one obtains:
\[
\begin{array}{c|rrrrr}
 C & I & \hbox{nonzero translation} & \hbox{slope }{-1} & \hbox{slope }2 & \hbox{slope }3\\
 \#C&1&4&5&5&5\\
 \dim\ker((I\otimes C)S-I)&6&2&3&1&1 .
\end{array}
\]
These dimensions are obtained by substitution on the nine displayed monomials, discarding terms affine in either variable and reducing the matrix over \(F\). Thus the stable count is \((5^6+4\cdot5^2+5\cdot5^3+10\cdot5)/20=820\). Transposition pairs the remaining classes. Thus the union gives \((562546+820)/2=281683\) classes and the intersection gives \((5536+820)/2=3178\).

It remains to distinguish a stable class from one actually represented by a symmetric matrix. For a nontranslation affine map different from the identity, move its fixed point to zero. For its slope \(a\), the eigenvalues on \(W\) are \(a^2,a^3,a^4\). For \(a=-1\) they are \(1,-1,1\), and for \(a=2,3\) they are \(-1,a^3,1\). A coefficient off the diagonal of an \((I\otimes C)S\)-fixed tensor must vanish unless the two eigenvalues multiply to 1. In the only such pair of distinct positions both eigenvalues are 1, so the two coefficients agree. Thus the tensor is symmetric, as it is for \(C=I\). If \(C\) is a nonzero translation, let \(R=C^3\), so \(R^2=C\). Another allowed conjugation puts the fixed tensor in the fixed space of \((R\otimes R)S\), whose fifth power is \(S\). In each case the orbit has a symmetric quotient label. Its unique representative in the span of the nine monomials is symmetric, and \(ak+st+D(s,k)\) is symmetric when the rows \((s,a)\) and columns \((k,t)\) use the same order. This finishes Theorem~\ref{th:census}.

\section{One spectrum, several rational defects}\label{sec:spectral}
Consider a real array \(V\) of angular velocities. Replace \(H_{iy}\) by \(H_{iy}\exp(itV_{iy})\) and differentiate row orthogonality at \(t=0\). The first-order equations are
\[
 \sum_y H_{iy}\overline{H_{jy}}\big(V_{iy}-V_{jy}\big)=0\quad(i,j=1,\ldots,25).
\]
The real defect is the dimension of this real solution space after removing the 49 directions of row and column rephasing, \(V_{iy}=r_i+c_y\). For the rational defect we take rational velocities, remove the same rephasings over \(\mathbb Q\) and count dimensions over \(\mathbb Q\). Banica includes these 49 directions in both dimensions and conjectured equality for all Butson matrices \cite[Definition~2.8~and~Conjecture~2.9]{banica}. Banica and Codex already obtained strict inequality at a McNulty--Weigert matrix of order ten, with dephased real defect \(8\) and rational defect \(0\) \cite[Proposition~2.8~and~Theorem~4.5]{bc}.

How large can the gap between these dimensions be, even with the spectrum prescribed? Define the complex linear maps
\[
 A(V)_{ij}=\sum_y H_{iy}\overline{H_{jy}}V_{iy},\qquad
 B(V)_{ij}=\sum_y H_{iy}\overline{H_{jy}}V_{jy}.
\]
Each is five times a unitary map. Fixing the first row index in \(A\), or the second in \(B\), gives an orthogonal block after diagonal rephasing, with squared row norms 25. The angular Berezin operator \(A^{-1}B\) is therefore unitary \cite{karabegov,tadej}. Its spectrum includes multiplicities.

Ordinary rephasings cancel the column factors in the maps \(A(V)\) and \(B(V)\) and multiply \(A(V)_{ij}\) and \(B(V)_{ij}\) by the same row factor. Permutations reindex the operator. Thus we may use the normal form and phase gauge without changing the characteristic polynomial or the defects.

Index the four Galois embeddings by \(w\in F^\times\), sending \(\zeta\) to \(\zeta^{1/w}\). Write \(A_w,B_w\) for the resulting maps. Unless specified, we use the primary embedding \(w=1\). For \(F_5\otimes F_5\), Tadej's Fourier eigenbasis \cite[Theorem~5.1]{tadej} gives the characteristic polynomial below. The entry for \(5[1\,1]\) in \cite[p.~83]{tadej} gives full real dimension 145 and dephased defect 96.

\begin{theorem}\label{th:spectral}
Exactly six ordinary classes in the row-or-column translation subclass have Berezin characteristic polynomial \((z-1)^{25}(z^5-1)^{120}\). Their dephased real defects are all 96; their rational defects are \(96,16,16,16,16,20\) in Table~\ref{tab:abc}. The largest real-minus-rational defect in the subclass is 80, attained by four ordinary classes. After identifying transpose, there are five classes with the Fourier characteristic polynomial and three maximizing classes.
\end{theorem}

For clarity we give the transport calculation that relates spectra to velocities. The full real dimension is the complex fixed dimension of \(A^{-1}B\), since conjugation reverses the ordered row equations. For rational velocities split the coefficients in a rational basis of \(\mathbb Q(\zeta)\). Stacking the four conjugate systems gives the complexification of this rational system up to an invertible change of rows. Thus the full rational dimension is the dimension over \(\mathbb C\) of the \emph{intersection} of the four fixed spaces. To find it we need to relate their coordinates.

For \(U=H/5\), the maps of Karabegov \cite[Proposition~2.1~and~Theorem~5.1]{karabegov} and Tadej \cite[\mbox{(35)--(39)},~(56)]{tadej} are \(C_U=A/25\) and \(D_U=B/25\). For the constant profile, Banica and Codex give a weighted cycle formula for deformed Fourier products \cite[\mbox{proof of Theorem~10.1, pp.~42--43}]{bc}. Their Berezin matrix \cite[p.~17]{bc} is the entrywise conjugate of ours. For two factors of order five their generic real defect on the full phase torus is \(16\) \cite[Corollary~10.2]{bc}. We need the cycles for every profile, in coordinates common to all four embeddings.

Apply the invertible Fourier change
\[
 X_V(s,d,k,x)=\sum_{a,t}\zeta^{dt-ax}V_{(s,a),(k,t)}.
\]
At embedding \(w\) the operator is a weighted permutation. At \(z=(s,d,k,x)\) its value is \(\zeta^{g_w(z)}X_V(T_wz)\), where
\[
 j=k+wx,\quad r=\pi_k^{-1}(\pi_k(s)-wd),\quad
 T_wz=(r,(\pi_j(s)-\pi_j(r))/w,j,x),
\]
\[
 g_w(z)=\{D(s,j)-D(r,j)+D(r,k)-D(s,k)\}/w .
\]
To prove the identity on every input, let \(Y\) be the output, so \(A_w(Y)=B_w(V)\). Multiply the \(((s,a),(r,b))\) entry of this equation by \(\zeta^{(-aj+bk)/w}\) and sum over \(a,b\). On the left the sum over \(b\) selects block \(k\), and on the right the sum over \(a\) selects block \(j\). This gives
\[
 5\zeta^{(D(s,k)-D(r,k))/w}X_Y(s,d,k,x)
 =5\zeta^{(D(s,j)-D(r,j))/w}X_V(T_w z).
\]
For fixed \(s,k\), the indices \(x=(j-k)/w\) and \(d=(\pi_k(s)-\pi_k(r))/w\) determine \(j,r\) uniquely. Dividing gives the claimed gain \(g_w\). Since the change \(V\mapsto X_V\) is independent of \(w\), a joint fixed vector can be nonzero only where every two paths with the same endpoints accumulate the same phase.

Each cycle of \(T_1\) gives one fixed direction if its gain sum is zero and none otherwise. Thus \(D=0\) maximizes real defect. Counting cycles on the \(5^4\) states and subtracting 49 gives the last column of Table~\ref{tab:profiles}. In particular every nonconstant profile has real defect at most 64. For real velocities the linearized row and column equations are equivalent, by differentiating \(HH^*=H^*H=25I\) at a scaled unitary. This applies to rational velocities too. Hence the same defect bounds hold for transposes. The Fourier characteristic polynomial would force a fixed dimension of 145 by unitarity, which excludes all these profiles and their transposes without any further spectral invariance.

Call a cycle of \(T_1\) mixed if \(dx\ne0\). The zero or nonzero status of each of \(d,x\) is constant along a cycle. For the constant profile we use the nine coordinates of the gauge representative \(D=\sum_{2\le i,j\le4}D_{ij}s^ik^j\).

In the constant profile \(T_1=J:(s,d,k,x)\mapsto(s-d,d,k+x,x)\). There are 25 singleton components and 120 cycles of length five. Hence the target characteristic polynomial occurs exactly when all cycle sums vanish. On the nine-coordinate quotient the cycle-sum map has rank six. Here is also a direct criterion. On a mixed line \(k=hs+b\) with \(h=-x/d\ne0\), put \(P_h(b)=\sum_sD(s,hs+b)\). Summing the step gains around the cycle gives, up to sign, the centered second difference of \(P_h\) with step \(x\). Thus all sums vanish if and only if all these \(P_h\) are affine in \(b\). For \(\ell=2,3,4\) the coefficient of \(b^\ell\) is
\[
 -\sum_{i+j=4+\ell}D_{ij}\binom{j}{4-i}h^{4-i}.
\]
This follows by summing powers of \(s\); the possible exponent eight affects the constant term only. The powers of \(h\) in each sum are distinct, of degree at most two, and the indicated binomial coefficients are nonzero in \(F\). Testing \(h\ne0\) therefore kills exactly the six coefficients with \(i+j>5\). Unmixed cycles have zero gains. The remaining phases are
\(D=s^2k^2(A+Bs+Ck)\).

The affine substitutions \(s\mapsto us+v,\ k\mapsto rk+t\), with \(u,r\in F^\times\) and \(v,t\in F\), act on \((A,B,C)\) modulo~\eqref{eq:phase-gauge} by
\[
 (u^2r^2(A+3Bv+3Ct),\,u^3r^2B,\,u^2r^3C).
\]
For \(B=C=0\) distinguish zero and the two square classes. For exactly one nonzero cubic coefficient a translation kills \(A\) and scalings normalize that coefficient. If both are nonzero, the exponents of \(u,r\) on them have determinant \(5\), invertible modulo 4, so one obtains the last row of Table~\ref{tab:abc}.
\begin{table}[tbp]\centering\HouseTableSize
\begin{tabular}{@{}lrrrr@{}}\toprule
Representative \(D\)&Orbit size&\((|K_R|,|K_C|)\)&Real defect&Rational defect\\\midrule
\(0\)&1&\((25,25)\)&96&96\\
\(s^2k^2\)&2&\((5,5)\)&96&16\\
\(2s^2k^2\)&2&\((5,5)\)&96&16\\
\(s^3k^2\)&20&\((5,5)\)&96&16\\
\(s^2k^3\)&20&\((5,5)\)&96&16\\
\(s^2k^2(s+k)\)&80&\((5,5)\)&96&20\\\bottomrule
\end{tabular}
\caption{The 125 phases with the Fourier spectrum, modulo the phase gauge.}\label{tab:abc}
\end{table}

To calculate joint dimensions, notice that the \(w=-1,-2\) moves undo the \(1,2\) moves with opposite transported gains. The direct step of label \(2\) and the two-step route with labels \(1,1\) both lead to \(J^2z\). Subtract the gain on the two-step route from the direct gain. For a product phase \(D(s,k)=f(s)h(k)\), twice the discrepancy factors:
\[
 2\{g_2(z)-g_1(z)-g_1(Jz)\}
 =\big(f(s)-2f(s-d)+f(s-2d)\big)
   \big(h(k+2x)-2h(k+x)+h(k)\big).
\]
Expanding the rectangular differences on both sides verifies this identity. Substitution of \(s^2k^2,\allowbreak s^3k^2,\allowbreak s^2k^3\) gives
\[
 2\{g_2(z)-g_1(z)-g_1(Jz)\}
 =4d^2x^2\{A+3B(s-d)+3C(k+x)\}.
\]
The 65 components with \(dx=0\) contribute to both dimensions for every \(D\), as counted below for all profiles in the proof of Theorem~\ref{th:off-fourier-gap}. For \(dx\ne0\) a joint direction survives precisely when the discrepancy vanishes around the entire cycle. Indeed the step with label 1 is already consistent, and agreement with its square and the two inverse steps then suffices. Its slope forces \(Cx=Bd\); its value at \(s=0,\ k=b\) then forces \(A+3Cb=0\). The zero polynomial gives 80 additional components, one for each choice of \(d,x\ne0\) and \(b\in F\). If \(B,C\ne0\), each of the four values of \(d\) determines \(x\) and \(b\). In all other cases there is no additional component. Subtracting 49 gives the table. Even outside this isospectral locus \(65\) unmixed directions survive in the constant profile, while its full real dimension is then strictly smaller than 145. The gap there is therefore strictly less than \(145-65=80\). Transposition interchanges the two single-cubic classes and fixes the remaining four. This proves Theorem~\ref{th:spectral}.

For instance, the phase \(s^2k^2\) gives full dimensions \(145\) and \(65\) in Banica's convention. We next exclude the Fourier polynomial and ask whether all four individual spectra together determine the rational defect.

\begin{theorem}\label{th:off-fourier-gap}
Among the matrices in \(BH(25,5)\) with \(K_R\ne0\) or \(K_C\ne0\) whose angular Berezin characteristic polynomial at \(w=1\) differs from \((z-1)^{25}(z^5-1)^{120}\), the largest difference between the dephased real and rational defects is \(48\). A matrix of profile \(00001\) attains it and has the same characteristic polynomial as the zero-phase matrix of that profile at each of the four Galois embeddings. Both have dephased real defect \(64\); their dephased rational defects are \(16\) and \(40\), respectively.
Equality holds precisely when the matrix or its transpose is ordinarily equivalent to~\eqref{eq:normal-form} with \(\pi_4=(3\,4)\), \(\pi_k=\mathrm{id}\) for \(k\ne4\), and
\[
 D(s,k)=A u^2v^2+B u^2v^3+C u^3v^2,\qquad
 u=s-1,\quad v=k-4,\quad (A,B,C)\in F^3\setminus\{0\}.
\]
There are \(26\) attaining ordinary classes, or \(13\) when transpose is also allowed.
\end{theorem}
\begin{proof}
\proofstep{Bounding the gap}
By the invariance under ordinary equivalence proved before Theorem~\ref{th:spectral}, we may work in the normal form.

In every row profile the gains vanish on the states with \(dx=0\). There are \(25\) fixed states with \(d=x=0\), twenty cycles with \(d=0\) and \(x\ne0\) (translate \(k\)), and twenty with \(x=0\) and \(d\ne0\) (translate \(\pi_k(s)\)). Each also gives one joint direction, since all four steps preserve these components. The rational defect is therefore at least \(65-49=16\).

For a nonconstant profile fix \(x\ne0\) and consider \(T_1^5\) on the 20 mixed states at \(k=0\). At layer \(k\) encode a state by the two distinct rows \(a=s\) and \(b=\pi_k^{-1}(\pi_k(s)-d)\). The next pair is \((b,c)\). The update for \(d\) gives \(\pi_{k+x}(b)-\pi_{k+x}(c)=\pi_{k+x}(a)-\pi_{k+x}(b)\), making \(\pi_{k+x}(b)\) the midpoint of \(\pi_{k+x}(a),\pi_{k+x}(c)\). A fixed return orders five distinct rows. Indeed, on a cycle of five positions a repetition would be either adjacent or at distance two, and the midpoint rule turns the latter into the former. This order \(\alpha:i\mapsto a_i\) determines the initial pair. Call the six output-affine cosets tags. The tag of \(\pi_{ix}\circ\alpha\) must make the images of \(i-1,i,i+1\) an affine progression. At \(i=0\), normalizing the images of 0 and 1 forces the image of 4 to be 4, leaving only the identity tag and \((2\,3)\).

In the right action on the six tags, \(\gamma\in S_5\) fixes the coset of \(g\) precisely when \(g\gamma g^{-1}\in\AGL\), giving fixed-tag count \(|C_{S_5}(\gamma)|\,|\gamma^{S_5}\cap\AGL|/20\). For the nonidentity affine types (5-cycle, double transposition, 4-cycle) these counts are \(5\cdot4/20=1\), \(8\cdot5/20=2\), and \(4\cdot10/20=2\); all other nonidentity types fix none. Thus only the identity fixes three distinct tags. The \(120\) elements act freely on the \(120\) ordered triples of distinct tags, so the action is sharply three-transitive. A nonzero input translation fixes only the identity tag, so translating the two choices at 0 gives the identity and a different second choice at each position.

A repeated source tag must hit identity, ruling out two repeated tags. With at least three source tags and one repeated, the singletons must take their second choices, prescribing three images. If all five tags differ, two admissible permutations would agree on at least three images, since each can hit identity at most once. Thus there is at most one fixed return in either case. With two source tags a return requires multiplicities \(4+1\), and exactly \(120/(6\cdot5)=4\) permutations send that ordered pair of tags to its prescribed images. With \(f\) fixed returns the number of mixed return cycles is at most \(f+(20-f)/2\). Each lifts to one primary cycle and contributes at most one fixed direction. Adding 65 unmixed cycles to the four mixed sectors gives real defect at most \(65+4\cdot12-49=64\), strictly less unless the tag multiplicities are \(4+1\). For a column-only matrix apply these two bounds to its transpose, which is row-only by definition and hence nonconstant by Lemma~\ref{lem:normal}. Transposition preserves both defects.

For the constant profile, use the gauge-reduced \(D=\sum_{2\le i,j\le4}D_{ij}s^ik^j\). Outside the Fourier spectrum at least one mixed cycle has nonzero gain. Choose the largest \(m\ge2\) for which \(c_m(h)=[b^m]P_h(b)\) is not the zero polynomial in \(h\). The coefficient formula above gives \(\deg c_m\le4-m\). Hence at least \(m\) of the four nonzero slopes have \(c_m(h)\ne0\). At each such slope and each \(x\ne0\) the centered second difference of \(P_h\) has degree \(m-2\), with nonzero leading coefficient \(m(m-1)x^2c_m(h)\). It is nonzero at at least \(7-m\) of the five intercepts. Since a mixed cycle is determined by \((h,x,b)\), at least \(4m(7-m)\ge40\) cycles fail to contribute. The real defect is at most \(145-40-49=56\), giving a gap of at most \(40\) on this part of the subclass.

\proofstep{Two matrices with matching spectra}
Take \(\pi_4=\tau=(3\,4)\) and \(\pi_k=\mathrm{id}\) otherwise. To attain 48 we need zero gain on every primary cycle and an inconsistency on every mixed joint component. The following table uses only two nonzero columns. Set
\[
 D(s,2)=f(s)=s-s^3,\quad D(s,3)=g(s)=2s^3+2s^2+s,\quad
 D(s,0)=D(s,1)=D(s,4)=0 .
\]
This is profile \(00001\); the converse in Lemma~\ref{lem:normal} gives a fifth-root Hadamard matrix with nonzero row kernel.

Fix \(x\ne0\) and consider the mixed states. Write \(b=s+(k-4)d/x\) at the four regular layers \(k\ne4\), and \(b=s\) at layer \(4\). A regular-to-regular move preserves \(d\) and subtracts \(wd\) from \(s\). Entry into layer \(4\) reaches row \(b\); on leaving it, the updated Fourier index \(d\) is \((b-r)/w\), where \(r\) is the new row. These moves all preserve \(b\). For \(T_1\), each regular-to-regular step subtracts \(d\) from \(s\). The last regular layer before \(4\) has row \(b+d\); the step into layer \(4\) reaches row \(b\) with Fourier index \(\tau(b+d)-\tau(b)\). The next step gives the return on the layer \(4+x\):
\[
 d\longmapsto b-\tau\bigl(2\tau(b)-\tau(b+d)\bigr).
\]
On \(F^\times\) this is \((1\,2)(3\,4)\) for \(b=0,2\), the identity for \(b=1\), and \((1\,3)(2\,4)\) for \(b=3,4\). Thus each mixed \(x\)-sector has four cycles of length five and eight of length ten.

Define \(\Delta_d^2 u(c)=u(c+d)-2u(c)+u(c-d)\). In a cycle of \(T_1\), the two neighbors of a regular visit at \(s\) have row coordinates \(s+d\) and \(s-d\): this also follows from the update rule for \(d\) when the preceding layer is \(4\). Summing the rectangular gains collects the two neighboring phases minus twice the central phase in each column. The contribution from the visits corresponding to one return label \(d\) is therefore
\[
 \Delta_d^2 f(b+2d/x)+\Delta_d^2 g(b+d/x)
 = (b-1)d^2 .
\]
Indeed the two second differences at \(c\) are \(-cd^2\) and \((2c-1)d^2\). The term vanishes at the fixed returns \(b=1\), and in every two-cycle the two squares sum to zero in \(F\). All primary cycle sums vanish. Moreover, if \(S_\lambda(s,d,k,x)=(s,\lambda d,k,\lambda x)\), then the transport formulas give
\[
 T_wS_\lambda=S_\lambda T_{\lambda w},\qquad
 g_w(S_\lambda z)=\lambda g_{\lambda w}(z).
\]
Taking the first index to be 1 gives \(T_1 S_w=S_w T_w\) and \(g_1(S_wz)=w g_w(z)\), so every single-embedding cycle sum vanishes. Each weighted cycle can be changed to its unweighted cycle by rescaling its coordinates successively. Thus the two matrices with phase \(D\) and phase \(0\) have the same characteristic polynomial at every embedding, namely
\[
 (z-1)^{25}(z^5-1)^{56}(z^{10}-1)^{32}.
\]
The multiplicity \(113\) at \(1\) differs from the Fourier value \(145\) and gives real defect \(113-49=64\).

For the joint dimensions it suffices to take \(x=1\): \(S_\lambda\) permutes the four step labels and scales all gains by a nonzero scalar, which preserves consistency. The moves between regular layers connect all four states at a fixed \((b,d)\). As the regular source layer \(k\) varies, \(t=s-b=(4-k)d\) runs through \(F^\times\). A step into layer \(4\) sends \(d\) to \(d\,\rho_b(t)\), where
\[
 \rho_b(t)=\frac{\tau(b+t)-\tau(b)}t,\qquad t\in F^\times .
\]
These are all the links to the exceptional layer, since the reverse step is the step with label \(-w\). Every exceptional index meets a regular one. A path through the exceptional layer multiplies a regular index by a ratio of values of \(\rho_b\), and each such ratio occurs. The regular indices in one component are therefore one coset of the subgroup generated by these ratios. At \(b=0,1,2,3,4\) the value sets are respectively \(\{1,2,3\},\{1,4\},\{1,2,3\},\{2,3,4\},\{2,3,4\}\). There is one component at each \(b\ne1\) and two at \(b=1\), with regular indices in \(\{1,4\}\) and \(\{2,3\}\).

In each of these six components compare the steps \(0\to1\to2\) in the regular layers with the direct step \(0\to2\). Write \(z_i=(s_i,d,i,1)\), where \(s_i=b-(i+1)d\). Again subtract the two-step gain from the direct gain. The two-step path has gains \(0\) and \(f(s_1)-f(s_2)\); the direct gain at step label \(w=2\) is \((f(s_0)-f(s_2))/2\). Hence
\[
 2\bigl(g_2(z_0)-g_1(z_0)-g_1(z_1)\bigr)=\Delta_d^2 f(b-2d).
\] For \((b,d)=(0,1),(1,1),(1,2),(2,2),(3,1),(4,1)\) the right sides are \(2,1,2,3,4,3\) in \(F\). Each discrepancy forces a jointly fixed vector to vanish on its component. In contrast, at zero phase each of the six components in every mixed sector gives a joint direction. The rational defects are therefore \(65-49=16\) and \(65+4\cdot6-49=40\), respectively. The first matrix attains the bound \(64-16=48\).

\proofstep{Classifying equality}
The constant-profile bound excludes equality there. The strict nonconstant bound leaves only multiplicities \(4+1\), after transposing a column-only matrix if necessary. Pair transitivity on tags and an affine translation of the exceptional fibre put this profile in the literal \(00001\) form by Lemma~\ref{lem:equiv}. Equality forces real defect \(64\) and rational defect \(16\). In profile \(00001\) the primary permutation has \(65+4(4+8)=113\) cycles, so real defect \(64\) requires every primary cycle gain to vanish.

Use centered variables \(u=s-1,v=k-4\), with each polynomial degree at most four. Modulo~\eqref{eq:phase-gauge}, the terms \(f(s)+k j(s)+g(k)\) remove \(v\)-degrees \(0,1\) and \(u\)-degree \(0\). The regular slopes then remove \(uv^2,uv^3,uv^4\); at the exceptional fibre \(\tau(1+u)-1=u^3\), so the remaining slope removes \(u^3v^4\) using \(1-v^4\). These are exactly the terms removed by the gauges, leaving the eight monomials \(u^iv^j\), \(2\le i,j\le4\), \((i,j)\ne(3,4)\), with coefficients \(a_{ij}\).

Write \(P(u,v)\) for this representative and put \(\beta=b-1\). The passage with regular index \(d\) contributes \(-[v^4]\Delta_d^2P(\beta-vd/x,v)\), with the difference in the first variable: the exceptional term is zero, and the sum of each power of \(v\) up to degree six vanishes except at degree four, where it is \(-1\). Thus its signed gain is
\[
 H_{b,x}(d)=-2(a_{24}+\beta^2a_{44})d^2
 +(a_{33}+4\beta a_{43})d^3/x-2(a_{42}/x^2+a_{44})d^4.
\]
At \(b=x=1\) the three separate returns \(d=1,2,3\) give, after division by \(d^2\), a quadratic with three roots. Hence \(a_{24}=a_{33}=a_{42}+a_{44}=0\). The return at \(b=1,x=2,d=1\) gives \(-a_{42}+a_{44}=0\), and the paired return at \(b=0,x=1,d=1,2\) gives \(4a_{43}=0\). Conversely the gain vanishes on each passage for the three remaining coefficients \(A=a_{22}, B=a_{23}, C=a_{32}\).

In each of the six mixed components at \(x=1\), choose regular indices \(\pm a\) in that component, taking \(a=1\) except in the second \(b=1\) component, where \(a=2\). Let \(L_\ell(d)\) be the gain along the regular centered layers \(1\to2\to\ell\) minus the direct gain from \(1\) to \(\ell\).

Expanding at rows \(s=b-vd\), with \(A'=A+3(b-1)C\), gives
\[
 \frac{(L_3(a),L_3(-a),L_4(a))}{a^2}
   =\bigl(3(A'+B)+2aC,\ 3(A'+B)-2aC,\ -A'-2B+2aC\bigr).
\]
A joint vector nonzero anywhere in a component is nonzero at every comparison vertex, so the two paths in each comparison must have equal gains. The first two entries differ by \(4aC\), so \(C=0\). The other equations then give \(A=B=0\). Thus for a nonzero coefficient vector joint vectors vanish on every mixed component, in all sectors by the scaling \(S_\lambda\) above. Its rational defect is \(16\); the zero coefficient has rational defect \(40\) as before. All these phases have real defect \(64\), which excludes the Fourier polynomial in either orientation by the multiplicity argument above.

Finally, Lemma~\ref{lem:equiv} fixes the singleton fibre and forces the common row change to be affine by the regular fibres. Write the changes as \(u\mapsto\lambda u+h\), \(v\mapsto\mu v\), with \(\lambda,\mu\in F^\times\). In the exceptional fibre \((\lambda u+h)^3\) must be affine in \(u^3\), so \(3\lambda^2h=0\) and \(h=0\). Conversely any two centered scales are realized, with row-output slopes \(\lambda\) and \(\lambda^3\) in the regular and exceptional fibres. The three coefficients are independent modulo~\eqref{eq:phase-gauge}, so the exact remaining action is
\[
 (A,B,C)\longmapsto
 (\lambda^2\mu^2A,\lambda^2\mu^3B,\lambda^3\mu^2C).
\]
If \(B=C=0\), the nonzero \(A\) has two square classes. If exactly one of \(B,C\) is nonzero, normalize it to \(1\); the remaining action on \(A\) is by squares, giving \(A=0,1,2\). For example keeping \(B=1\) forces \(\mu=\pm1\), and both square multipliers occur. If \(BC\ne0\), \((\lambda,\mu)=(B^2C,BC^2)\) uniquely makes \(B=C=1\), leaving five choices of \(A\). This gives \(2+3+3+5=13\) row-side classes. They have a nonzero row kernel and a trivial column kernel, by Lemmas~\ref{lem:normal} and \ref{lem:equiv}; their transposes have only a column kernel and form a disjoint copy. Ordinary equivalence preserves the two kernel predicates, so adjoining transpose pairs exactly these two copies.
\end{proof}

\section{Finite checks and scope}
The profile check enumerates \(6^5\) profiles, reduces phase ranks over \(F\) and computes the fixed dimensions of the 400 maps \((A\otimes B)S\) in the transpose count. It also checks the explicit spectral witnesses.

The character calculation in Section~\ref{sec:spectral} proves the angular Fourier identity for every velocity. The spectral program tests that identity on one dense integral velocity at every site and embedding on seven matrices. These are the six representatives in Table~\ref{tab:abc} and the example with kernel orders \((5,1)\) in Section~2. Its separate test of the mixed-difference identity covers a basis of the nine-dimensional phase space, and its compatibility checks cover all 125 isospectral labels.

Each characteristic polynomial gives the dimension of one fixed space. The rational defect depends on the intersection of the four fixed spaces. Even the four characteristic polynomials together need not determine the rational defect. Both our counts and our sharp bounds concern the translation family. The case \(K_R=K_C=0\) remains outside this analysis.

\section{Formal verification}
On 2026-12-27, the deposited package built and replayed with Lean 4.37.1, the independent checker nanoda accepted its roots, and the proofs used only Classical.choice, Quot.sound and propext. Lean verifies 25 claims. They cover the normal form and equivalence criterion, the census and both tables, the fixed dimensions in the profile and transpose counts, and the two sharp gap bounds with their equality cases. The proofs also identify velocity dimensions with fixed-space dimensions, express the Berezin action as a weighted permutation in Fourier coordinates, classify the phases with Fourier spectrum in the constant profile and factor the characteristic polynomials of the pair in Theorem~\ref{th:off-fourier-gap} at all four embeddings.

The package reuses the checks of the same proof sources. The Lean kernel replay covered all 550 modules. For each claim, nanoda checked the statement, the theorem and the proof that they agree. These 75 declarations and their dependencies span 530 modules. The direct count of 284,041 row classes lies in this set. Only the Lean kernel checked the second count by summation over the ten profile orbits.

The normal form assumes a fifth-root Hadamard matrix. The reduction from unit phases to fifth roots preserves both permutations. The Lean proof of the bound of 80 in Theorem~\ref{th:spectral} uses the bound of 48 in Theorem~\ref{th:off-fourier-gap}. For the constant profile outside the Fourier spectrum at \(w=1\), the article counts lost cycles from the leading coefficient of a line sum. Lean uses six moments to bound the contribution of the surviving mixed cycles by 40. Both arguments give real defect at most 56 and gap at most 40.

\section*{Availability}
The \href{https://doi.org/\PaperDOI}{Zenodo deposit} for version \ReleaseVersion{}
(\PaperDate) contains the article and a supplement with the \LaTeX{} source,
Lean project, verification programs and reference outputs. The supplement
includes a file inventory, a guide to the checks and a map from the printed
claims to their Lean declarations.

\section*{Use of generative AI}
The author directed the research and takes responsibility for the paper. AI systems developed the mathematical arguments, produced the proofs and programs, and drafted the text.

\end{document}

%% file: publication-style.tex
\usepackage{iftex}
\iftutex
  \usepackage{lmodern}
  \usepackage{unicode-math}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage{amssymb}
  \input{glyphtounicode}\pdfgentounicode=1
  \pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\usepackage{array,booktabs,url}
\usepackage{microtype}% T18
\usepackage[hidelinks,unicode]{hyperref}% T20

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F}

\newcommand{\HouseTableSize}{\small}
\makeatletter
\def\@textbottom{\vskip\z@\@plus.5\linespacing}

\def\section{\@startsection{section}{1}%
  \z@{1.5\linespacing\@plus.5\linespacing}{.75\linespacing}%
  {\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{\linespacing\@plus.5\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\def\thm@space@setup{%
  \thm@preskip=.7\baselineskip\@plus.2\baselineskip\@minus.2\baselineskip
  \thm@postskip=\thm@preskip}

\newcommand{\proofstep}[1]{\par
  \addvspace{.5\linespacing\@plus.7\linespacing}%
  \noindent{\normalfont\bfseries #1.}\hskip5\p@\@plus\p@\@minus\p@
  \ignorespaces}

\AtBeginDocument{\let\house@label\label \def\label#1#{\house@labeli{#1}}}
\def\house@labeli#1#2{\house@label#1{#2}\ifvmode\nobreak\fi}

\let\house@makecol\@makecol
\def\@makecol{\ifvoid\footins\else
  \dimen@\dp\@cclv \setbox\@cclv\vbox{\unvbox\@cclv\kern-\dimen@}\fi
  \house@makecol}

\let\house@mmeasure\mmeasure@
\def\mmeasure@#1{\house@mmeasure{#1}\global\dt@ptrue}

\AtBeginDocument{\let\glb@currsize\relax}

\def\@cite#1#2{{\@citestyle[\citeform{#1}\if@tempswa,~#2\fi]}}

\def\@settitle{\begin{center}\baselineskip14\p@\relax
  \bfseries\@title\end{center}}
\let\house@maketitle\maketitle
\def\maketitle{\edef\shorttitle{\expandafter\expandafter\expandafter
  \unexpanded\expandafter\expandafter\expandafter{\shorttitle}}%
  \house@maketitle}
\makeatother

\allowdisplaybreaks

%% file: metadata.tex
\newcommand{\PaperTitle}{Enumeration and defect gaps for fifth-root Hadamard matrices\texorpdfstring{\\}{ }of order 25 with a nonzero projective translation}
\newcommand{\ShortPaperTitle}{Counts and defect gaps in order 25}

\newcommand{\PaperAuthor}{Benedek Blackthorn}
\newcommand{\PaperDOI}{10.5281/zenodo.25657873}
\newcommand{\PaperORCID}{0009-0004-3906-2919}
\newcommand{\ReleaseVersion}{1.0.0}
\newcommand{\PaperAuthorNote}{Independent researcher.
  ORCID \href{https://orcid.org/\PaperORCID}{\PaperORCID}.
  Version \ReleaseVersion.
  DOI \href{https://doi.org/\PaperDOI}{\PaperDOI}.}
\newcommand{\PaperDate}{27 December 2026}
\newcommand{\PaperKeywords}{complex Hadamard matrices, Butson matrices, translation kernels, Berezin spectrum}